\pdfoutput=1
\pdftrailerid{}

\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,booktabs,array}
\usepackage{enumitem,needspace,xurl,graphicx,placeins}
\usepackage{cite}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}

\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[2]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}\newcommand{\N}{\mathbb N}
\newcommand{\Prob}{\mathbb P}\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Fock}{\mathcal F}\newcommand{\D}{\mathcal D}
\newcommand{\ket}[1]{\lvert #1\rangle}\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\proj}[1]{\ket{#1}\bra{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}\newcommand{\dd}{\,\mathrm d}
\newcommand{\cDF}{c_{\mathrm{dF}}}\newcommand{\epsDF}{\eps_{\mathrm{dF}}}
\newcommand{\epsPA}{\eps_{\mathrm{PA}}}
\newcommand{\epsred}{\varepsilon_{\mathrm{red}}}
\DeclareMathOperator{\diag}{diag}\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\supp}{supp}
\numberwithin{equation}{section}

\hypersetup{
  pdftitle={Finite-key security of discrete-modulation CVQKD},
  pdfauthor={Anthony Leverrier}
}
\title{Finite-key security of discrete-modulation CVQKD}
\author{Anthony Leverrier\\[3pt]{\small\emph{Inria Paris, France}}}
\date{18 December 2026}

\usepackage[font=small,labelfont=bf]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}

\newcommand{\score}{\mathsf Q}
\newcommand{\cut}{K_{\!+}}
\newcommand{\FA}{F_{\!A}}
\newcommand{\Cq}{C_q}
\newcommand{\pass}{\mathcal P}
\newcommand{\G}{\mathcal G}
\newcommand{\A}{\mathcal A}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\tv}[2]{\tfrac12\norm{#1-#2}_1}
\newcommand{\opt}{b_{\mathrm{opt}}}
\newcommand{\rhot}{\widetilde\rho}
\newcommand{\word}{\mathbf i}
\newcommand{\randword}{\mathbf I}
\newcommand{\acc}{\mathsf{acc}}
\newcommand{\ok}{\mathsf{ok}}
\newcommand{\wmeas}{\mathsf w}
\newcommand{\lcode}[1]{\texttt{\small\detokenize{#1}}}
\definecolor{diagblue}{RGB}{64,89,160}
\definecolor{diagsienna}{RGB}{181,102,48}
\definecolor{diagink}{RGB}{34,34,34}

\begin{document}
\maketitle
\begin{abstract}
We establish composable finite-key security against general attacks for
discretely modulated continuous-variable quantum key distribution with
heterodyne detection. Although finite constellations break passive
linear-optical symmetry, the proof reduces parameter estimation to a virtual
heterodyne test via a sharp one-mode operator inequality and tightens the
Gaussian de Finetti reduction. This yields high finite-key rates for
practical constellations such as 64- and 256-QAM. The general security
theorem is formalised in Lean.
\end{abstract}

\section{Introduction}\label{sec:intro}

A Gaussian source has a symmetry that makes it particularly useful for
continuous-variable quantum key distribution (CVQKD). If Alice draws $n$
independent circularly symmetric Gaussian amplitudes of equal variance, any passive
rotation $U\in U(n)$ preserves their joint distribution~\cite{LKGC09}. A finite constellation
loses this symmetry~\cite[Sec.~VII]{Lupo20}. Even a rotation of two
signals can take Alice's amplitudes outside her alphabet. Yet finite
constellations are precisely what optical modulators can prepare. Examples
include probabilistically shaped quadrature amplitude modulation (QAM)
with 64 or 256 coherent states~\cite{Rou24,Mi26b}.

Can we still use the Gaussian de Finetti reduction~\cite{GD,SU} to bound
Eve's information after a joint attack on the whole block? This question
was left open in Ref.~\cite[Sec.~7]{GM}, which proved composable finite-key
security for Gaussian modulation with heterodyne detection and reverse
reconciliation without active symmetrisation. The key observation here is
that \emph{a quadratic score retains the symmetry}. If Alice assigns
complex values $X\in\C^n$ to her symbols and Bob records conjugated
heterodyne outcomes $Y\in\C^n$, then
\[
 \|UY-aUX\|^2=\|Y-aX\|^2\qquad (U\in U(n),\ a\in\R).
\]
We use a one-mode operator inequality to transfer the score test to a
virtual heterodyne measurement. We can then rotate the virtual records
inside the proof. Alice keeps her actual symbols for decoding, and
neither party has to implement the rotation.

\begin{figure}[!t]
\centering
\includegraphics[width=\linewidth]{figures/qam-meat.pdf}
\caption{\textbf{Key rates on acceptance at $\eps=10^{-80}$.}
From left to right, $n=10^8,10^{10},10^{12}$ transmitted signals (ideal
detectors, $0.2\,$dB/km loss, input excess noise $0.01$). QAM curves show
numerical evaluations of Theorem~\ref{th:main} for mean photon numbers
$\approx 0.75$ (64-QAM) and $\approx 1$ (256- and 1024-QAM), at $90\%$
reconciliation efficiency (using the eight-dimensional reference information
of Ref.~\cite[Eq.~(E.2)]{GM}); open squares mark 1024-QAM. Dots show QPSK
iMEAT rates from Ref.~\cite[Sec.~VIII and Fig.~4]{KGBK26} (distance-optimised
amplitude and radial postselection, $10\%$ testing, $95\%$ reconciliation
efficiency; dotted lines guide the eye).}
\label{fig:qam-meat-distance}
\end{figure}

\paragraph{Rates and scope.}
Figure~\ref{fig:qam-meat-distance} compares our numerical QAM key rates with
the quadrature phase-shift keying (QPSK) rates of Kamin \emph{et
al.}~\cite{KGBK26}. Two features stand out: 256-QAM already achieves
virtually the same rate as 1024-QAM across all distances shown, and at
$10\,$km and $n=10^8$ our QAM rates are roughly three times higher than the
QPSK benchmark (though the two protocols use different modulations, testing
fractions, and reconciliation models). As usual, the plotted rates are
conditioned on the protocol not aborting. Section~\ref{sec:main} also
compares our 64-QAM design against the asymptotic benchmark and shows how the
rate grows with constellation size at $\eps=10^{-10}$.

Theorem~\ref{th:main} handles continuous heterodyne measurements and
arbitrary infinite-dimensional attacks by Eve, and its proof is formally
verified in Lean~4.\footnote{Accompanying
repository \url{https://github.com/aleverrier/dm-cvqkd},
commit~\href{https://github.com/aleverrier/dm-cvqkd/tree/e5494b5467b6fa07980dbcdc03ee4e838f9ba84f}{\texttt{e5494b5467b6}}.}

\subsection*{Relation to earlier work}

\paragraph{Coherent states and small alphabets.}
Early coherent-state protocols combined Gaussian
modulation~\cite{GG02} with homodyne detection, followed by reverse
reconciliation~\cite{RR02,GG03} and heterodyne detection measuring both
quadratures~\cite{WLB04}. Parallel work explored
postselection~\cite{Sil02,NH03,NH06} and demonstrated pulsed homodyne
detection~\cite{Hir03} and polarisation encoding~\cite{Lor04}, while Heid
and Lütkenhaus analysed imperfect error correction and Gaussian
noise~\cite{HL06,HL07}. Discrete-modulation security analyses addressed
binary~\cite{Zhao09} and ternary~\cite{BW18} alphabets, four coherent
states for efficient reverse reconciliation at low signal-to-noise
ratios~\cite{LG09} (originally under a linear-channel assumption, later
revisited with decoy states~\cite[Secs.~III.A and IV]{LG11}), and
phase-shift keying with larger alphabets~\cite{SL10}.

\paragraph{Asymptotic rates.}
Against collective attacks, a central task is to bound Eve's information in
the Devetak--Winter rate~\cite{DW05}. Ghorai \emph{et al.}\ bounded the
covariance matrix by semidefinite programming~\cite{GGDL19}, while Lin,
Upadhyaya and Lütkenhaus directly optimised the key rate~\cite{LUL19} using
numerical QKD methods~\cite{CML16,WLC18}, with dimension reduction accounting
for truncating the infinite-dimensional Hilbert space~\cite{UVLL21}. Kaur, Guha and Wilde instead analysed Gauss--Hermite
constellations via continuity bounds~\cite{KGW21}. Building on Gaussian
extremality~\cite{WGC06} and the optimality of Gaussian attacks at fixed
covariance~\cite{NGA06,GPC06}, Denys, Brown and Leverrier (DBL) derived an
explicit asymptotic bound for arbitrary modulation~\cite{DBL21}, showing
that shaped 64- and 256-QAM already closely approach Gaussian
modulation~\cite[Sec.~11]{DBL21}.

\paragraph{Finite blocks.}
For squeezed-state protocols~\cite{CLV01}, Furrer \emph{et al.}\ used an
entropic uncertainty relation to prove finite-key security against coherent
attacks with homodyne detection~\cite{Furrer12}. For discrete coherent-state
alphabets, finite-size analyses have addressed Gaussian
attacks~\cite{PP21,SSL26} and collective attacks~\cite{LO22,KGLUL23}, while
binary protocols admit composable finite-key proofs against general
attacks~\cite{MMSK21,MYK23}, including a heterodyne-only
variant~\cite{YMK24}. For four states, Bäuml \emph{et al.}~\cite{BPWFA24}
and Pascual-García \emph{et al.}~\cite{PBALA25} applied entropy
accumulation~\cite{DFR20} with photon-number cutoffs, and Primaatmaja, Kon
and Lim combined dimension reduction with generalised entropy
accumulation~\cite{MFSR24,MR23} against sequential attacks~\cite{PKL24}.

More recently, the marginal-constrained entropy accumulation theorem (MEAT)
of Arqand and Tan~\cite{AT26} opened another route: Navarro \emph{et al.}\
developed conic optimisation for Rényi entropies~\cite{NGP26} and applied
finite-dimensional MEAT via finite-dimensional state
approximations~\cite[Lemma~B.2 and Apps.~C, F]{NAAP26}, while Kamin
\emph{et al.}\ proved an infinite-dimensional version (iMEAT) for arbitrary
discrete modulations and evaluated it numerically for QPSK~\cite{KGBK26}.

\paragraph{Experiments and larger constellations.}
Recent four-state demonstrations include fibre transmission~\cite{Haj25},
real-time postprocessing~\cite{Bod26}, and free-space links~\cite{Jak26},
alongside a shaped 16-QAM implementation by Wu \emph{et al.}~\cite{Wu26}.
Mi \emph{et al.}\ constrained the covariance matrix via the uncertainty
principle~\cite{Mi26a} and analysed finite-block constellations up to
256-QAM under collective attacks~\cite{Mi26b}.

\paragraph{The symmetry used here.}
Infinite-dimensional de Finetti theorems~\cite{RC09} and postselection for
quantum channels~\cite{CKR09} motivated symmetry reductions for optical
protocols~\cite{LGRRC13}, and phase-space rotations supplied stronger
symmetry~\cite{LKGC09,L12,L15} culminating in the Gaussian de Finetti
theorem~\cite{GD,SU}. Earlier studies of two-way CVQKD and heterodyne energy
tests also examined exploiting symmetry without actively rotating the
data~\cite{GDL19,Lupo21}. As Leverrier and Grangier noted~\cite[Sec.~V and
App.~F]{LG11}, a rotationally invariant test does not by itself make Eve's
attack symmetric, which originally motivated active symmetrisation. Here,
our one-mode inequality reduces the discrete test to a rotationally invariant
heterodyne test for any attack, allowing us to apply the virtual
symmetrisation of Ref.~\cite{GM} directly.

\subsection*{Proof strategy}

We build directly on the Gaussian-modulation proof of Ref.~\cite{GM},
reusing its finite-precision multidimensional
reconciliation~\cite[App.~B.1 and Lemma~B.1]{GM}~\cite{MD,JKL11}, its
virtual symmetrisation~\cite[App.~C.3]{GM}, and its truncated Gaussian de
Finetti expansion~\cite[Lemma~C.1]{GM}. Four new ideas extend the proof to
discrete modulation and sharpen the finite-key bound:

\begin{enumerate}
\item \textbf{Reducing discrete parameter estimation to a virtual
heterodyne test (Section~\ref{sec:main}, Appendix~\ref{app:one-mode}).}
We represent Alice's discrete source using an entangled state whose
measurement on Alice's mode prepares her exact coherent states. Replacing
the hard pass/fail score threshold by a smooth exponential weight
$e^{-s\score}$, we prove a sharp single-mode inequality that upper-bounds
this weighted discrete test by a multiple of a virtual heterodyne test, even
in the presence of arbitrary entanglement with Eve. Because the comparison
factor grows with Bob's amplitude $|y|$, we split Bob's outcome plane into a
few concentric disks so that larger penalties apply only to the rare signals
with large amplitude. Inside the virtual symmetrisation, we apply the passive
rotations to the measurement operators rather than to Alice's discrete
symbols, allowing a single rotationally invariant test operator to cover
all rotations at once.

\item \textbf{Eliminating the $O(n^4)$ de Finetti prefactor from parameter
estimation (Section~\ref{sec:excluded}, Appendix~\ref{app:change}).}
The Gaussian de Finetti theorem writes a symmetric purified state as a
superposition over i.i.d.\ Gaussian states. To discard Gaussian components
incompatible with the observed score, Ref.~\cite{GM} applied Cauchy--Schwarz
to that integral, incurring the large $O(n^4)$ prefactor $\cDF$ of the
Gaussian de Finetti reduction. Here we observe that multiplying a Gaussian
component by the exponential score weight simply rescales it into another
Gaussian state. Changing variables inside the integral and using the
resolution of the identity for $SU(2,2)$ coherent states removes this
$O(n^4)$ prefactor from parameter estimation altogether (which also sharpens
Ref.~\cite{GM}).

\item \textbf{Single smooth operator bound exploiting conditional
covariance (Sections~\ref{sec:main} and~\ref{sec:filter},
Appendix~\ref{app:filter}).}
For each compatible Gaussian state, we need to upper-bound Eve's
conditional state given Bob's outcome by a multiple of her average state, up
to a small smoothing error. Ref.~\cite{GM} did this with two separate
spectral projections that do not commute. Replacing them by a single smooth
operator rescaling (defined via a linear matrix equation) gains a factor of
$1/4$---saving two bits of key---and lets us bound the smoothing error
using the exact overlap between Eve's average and conditional eigenbases
(Appendix~\ref{app:filter} connects this to earlier operator inequalities).

\item \textbf{Averaging orthogonal embeddings on the purifying system
(Section~\ref{sec:copies}, Appendix~\ref{app:shift}).}
The $O(n^4)$ de Finetti prefactor still appears when combining the smoothing
errors of individual Gaussian states into a single trace-distance bound.
Because the optical tests act only on Alice and Bob and never touch the
purifying system $E_0$, we can embed the purified state into $q$ orthogonal
subspaces of $E_0$ and average the resulting $q$ representations. This
divides the de Finetti prefactor by $q$ at the tiny cost of raising the
photon-number cutoff by $q-1$, saving several thousand bits of secret key at
$n=10^8$.
\end{enumerate}

Section~\ref{sec:protocol} describes the protocol.
Sections~\ref{sec:main} and~\ref{sec:proof} state and prove the security
theorem. Section~\ref{sec:discussion} discusses the scope of the result
and the Lean formalisation, and Appendices~\ref{app:optical}--\ref{app:filter} prove the four new
technical lemmas.

\section{The protocol}\label{sec:protocol}

We use the ideal optical model and conventions of Ref.~\cite[Sec.~2]{GM}:
ideal coherent-state preparation, ideal heterodyne detection with vacuum
variance $1$, an authenticated classical channel, fresh trusted local
randomness, and a block length $n\ge4$ divisible by four. Eve applies an
arbitrary joint quantum channel mapping Alice's $n$ optical modes to Bob's
$n$ modes and her own (separable) Hilbert space $E$.

\begin{enumerate}
\item \textbf{Preparation and heterodyne measurement.} Alice fixes a finite
constellation of $m$ coherent states $\{\ket{\alpha_i}\}_{i=1}^m$ with
probabilities $p_i\ge0$ ($\sum_{i=1}^m p_i=1$)---for instance the
probabilistically shaped 64- and 256-QAM constellations in
Fig.~\ref{fig:constellations}---together with complex numbers
$(\xi_i)_{i=1}^m$ assigned to the symbols for parameter estimation (these
may be public). She draws $n$ independent symbols
$\randword=(I_1,\ldots,I_n)\in\A^n=\{1,\ldots,m\}^n$ according to $(p_i)$
and sends $\ket{\alpha_{I_\nu}}$. Bob performs heterodyne detection on each
mode, obtaining outcomes $\beta_\nu$, and the records used in the optical
tests are
\begin{equation}\label{eq:records}
 X_\nu=\xi_{I_\nu},\qquad Y_\nu=\overline{\beta_\nu},
 \qquad 1\le\nu\le n.
\end{equation}
Allowing weights $\xi_i$ that differ slightly from $\alpha_i$ (much like
the symbol-dependent weights in DBL~\cite[Eqs.~(7)--(9)]{DBL21}) gives extra
freedom to tighten each optical test, while Alice still uses the true symbols
when decoding. Conjugating Bob's outcome $\beta_\nu$ ensures that passive
rotations act identically on $X$ and $Y$~\cite[Sec.~2.1]{GM}.

\begin{figure}[!t]
\centering
\includegraphics[width=\linewidth]{figures/constellations.pdf}
\caption{\textbf{Probabilistically shaped coherent-state constellations
used in Figs.~\ref{fig:qam-meat-distance} and~\ref{fig:qam-size-distance}.}
Left: the $8\times 8$ mildly stretched 64-QAM grid ($\E|\alpha|^2\approx
0.75$). Right: the $16\times 16$ regular-grid 256-QAM constellation
($\E|\alpha|^2\approx 1$). Marker colour and size encode the discrete-Gaussian
symbol probability $p_i$ (clipped at $10^{-6}$ on the colour bar so rare
outer states remain visible). For the regular-grid discrete Gaussian see
Ref.~\cite[Eq.~(27)]{DBL21}.}
\label{fig:constellations}
\end{figure}

\item \textbf{Preliminary test and multidimensional reconciliation.} Bob first
checks whether $Y$ lies in a fixed acceptance region $\mathcal B\subseteq\C^n$
and aborts otherwise. He then picks a uniformly random raw key
$Z\in\{0,1\}^{2n}$, computes the finite-precision reconciliation message
$c=\mathcal M_Z(Y)$ of Ref.~\cite[App.~B.1]{GM}---a variant of
multidimensional reconciliation~\cite{MD,JKL11} that groups four modes into
each $\R^8$ block and quantises the block norms and rotation
coefficients---and sends $c$ together with a $t$-bit syndrome $S=HZ$ for a
fixed parity-check matrix $H$.

\item \textbf{Decoding and optical test.} Alice runs any fixed
decoder on $(\randword,c,S)$, obtaining either a guess
$\widehat Z\in\{0,1\}^{2n}$ or a decoding failure. Let
$\pass_{\word}\subseteq\C^n$ denote the set of Bob's outcomes that pass the
optical tests below for Alice's symbol string $\word$. Because Alice sees
only the quantised message $c$ rather than $Y$ itself, she considers the set
of all records $y$ consistent with $(\widehat Z,c,S)$,
\begin{equation}\label{eq:cell-def}
 \mathcal C(\widehat Z,c,S)
 =\{y\in\mathcal B:\ \mathcal M_{\widehat Z}(y)=c,\ H\widehat Z=S\}
\end{equation}
and announces that her test passed only if decoding succeeds and every such
record passes:
\begin{equation}\label{eq:certificate}
 \mathcal C(\widehat Z,c,S)\subseteq\pass_{\randword},
\end{equation}
aborting otherwise. Whenever decoding succeeds accurately ($\widehat Z=Z$)
and Alice's test~\eqref{eq:certificate} passes, Bob's actual record $Y$ lies
in $\mathcal C(Z,c,S)\subseteq\pass_{\randword}$ and therefore passes the
optical tests. In
practice, Alice checks~\eqref{eq:certificate} using the explicit blockwise
quantisation-error bound of Ref.~\cite[App.~B.2]{GM}, which bounds both the
quadratic score and each coordinate magnitude $|y_\nu|$ across the entire set
$\mathcal C(\widehat Z,c,S)$.

\item \textbf{Verification and privacy amplification.} Only after Alice
announces that her test passed does Bob draw a fresh random seed $V$ and
send $(V,h_V(Z))$, where $h_V$ is an $r$-bit two-universal hash
function~\cite{CW79}. Alice accepts ($\acc$) if $h_V(\widehat Z)=h_V(Z)$ and
aborts otherwise. Upon acceptance, they use a fresh random seed $F$ to pick
an $\ell$-bit two-universal hash function $g_F$ and output the final keys
$K_A=g_F(\widehat Z)$ and $K_B=g_F(Z)$. Whenever the protocol aborts (at
steps 2, 3, or 4), the parties output an abort flag without postselection.
\end{enumerate}

\paragraph{Optical tests with amplitude caps.}
For real coefficients $a,h$ with $h\ge a^2$, define the quadratic score
\begin{equation}\label{eq:profile}
 \score(x,y)=|y-ax|^2+(h-a^2)|x|^2=h|x|^2+|y|^2-2a\Rea(\bar xy),
\end{equation}
whose sum over the $n$ signals is invariant under $(X,Y)\mapsto(UX,UY)$ for
every $U\in U(n)$. Each optical test specifies symbol weights $(\xi_i)$,
coefficients $(a,h)$, a score threshold $\tau$, an overall amplitude limit
$d_{\max}$, and a short list of smaller radii $d_k$ together with upper
limits $N_k\in\N_0$ on how many signals may exceed each $d_k$. The test
passes when
\begin{equation}\label{eq:test}
 \frac1n\sum_{\nu=1}^n\score(X_\nu,Y_\nu)\le\tau,\qquad
 \max_\nu |Y_\nu|\le d_{\max},\qquad
 \#\{\nu:|Y_\nu|>d_k\}\le N_k\quad\text{for all }k.
\end{equation}
Unlike the quadratic score, these amplitude bounds do not need rotational
symmetry: their role is simply to limit how often Bob sees a large $|Y_\nu|$,
where comparing discrete and heterodyne tests is more expensive. The protocol
uses three tests of this form (each with its own weights, threshold, and
radii): $\pass_{\word}$ consists of the records passing both the score and
energy tests, and is chosen to sit inside the passing region of Bob's energy
test:
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Test & Coefficients & Averaged quantity & Passing records\\
\midrule
Score & $h\ge a^2$ & $\score(X_\nu,Y_\nu)$ & $\pass_{\word}$\\
Energy & $h=1,\ a=0$ & $|X_\nu|^2+|Y_\nu|^2$ & $\pass_{\word}$\\
Bob's energy & $h=a=0$ & $|Y_\nu|^2$ & Contains $\pass_{\word}$\\
\bottomrule
\end{tabular}
\end{center}
Bob's preliminary test $\mathcal B$ plays a separate role, deciding solely
whether he transmits $(c,S)$.

\section{Main security theorem and constellation scaling}
\label{sec:main}

We first introduce the three ingredients that enter our security
theorem---the one-mode optical comparison, the set of Gaussian states
compatible with the tests, and the smoothing bound on Eve's state---before
stating the main theorem and discussing how the key rate scales with
constellation size.

\subsection{Three ingredients of the security theorem}
\label{sec:sampler}\label{sec:retained}\label{sec:spectral}

\paragraph{1. Entanglement-based source and one-mode comparison.}
As in the standard entanglement-based description~\cite{HJW93,GCWTG03} (see
Ref.~\cite[Secs.~3--4]{DBL21} for discrete modulation), we represent Alice's
source by a pure bipartite state measured on her local mode. Here we allow an
arbitrary invertible $m\times m$ matrix $W$ in Alice's virtual measurement,
keeping track of its operator norm. Stacking the weighted signal states
$v_i=\sqrt{p_i}\ket{\alpha_i}$ ($1\le i\le m$) into a vector $v$, we set
\begin{equation}\label{eq:source}
 Z_0=\sum_{k=0}^{m-1}\|(W^{-1}v)_k\|^2,\qquad
 b_k=Z_0^{-1/2}(W^{-1}v)_k,\qquad L=\sqrt{Z_0}\,W.
\end{equation}
Then the unit vector $\ket{\Omega}=\sum_{k<m}\ket{k}_A\otimes b_k$ is a pure
bipartite state on Alice's mode $A$ and the transmitted mode: if $P_m$
projects $A$ onto the first $m$ Fock states, then applying row $i$ of $LP_m$
reproduces Alice's exact preparation,
$(\bra{i}LP_m\otimes I)\ket{\Omega}=\sqrt{p_i}\ket{\alpha_i}$. Because
$v=(L\otimes I)b$ with $\|v\|=\|b\|=1$, the overall $n$-mode norm factor
\begin{equation}\label{eq:bare}
 \FA=\|L\|^{2n}\ge 1
\end{equation}
reaches its minimum $\FA=1$ whenever $W$ is a nonzero scalar multiple of a
unitary (in particular $W=I$). Choosing a more general $W$ can dramatically
shrink the score comparison constant below at the cost of a larger $\FA$, so
we tune $W$ to maximise the final key rate.

For any fixed outcome $y\in\C$ of Bob and parameter $s\ge0$, we
upper-bound the exponentially weighted discrete measurement by a virtual
heterodyne measurement for every single-mode state $u\in\Fock(\C)$:
\begin{equation}\label{eq:single}
 \sum_{i=1}^m e^{-s\score(\xi_i,y)}\bigl|(LP_m u)_i\bigr|^2
 \le e^{\kappa(y)}\int_\C e^{-s\score(x,y)}|\langle x|u\rangle|^2\,
 \frac{\dd^2x}{\pi}.
\end{equation}

\begin{lemma}[One-mode comparison]\label{lem:disk}
Let $C_m$ be the $m\times m$ truncated creation matrix with entries
$(C_m)_{k+1,k}=\sqrt{k+1}$ and zeros elsewhere, and set
\begin{equation}\label{eq:matrices}
 D_y=\diag_i\exp\!\left[s\left(a\bar\xi_i y-\tfrac h2|\xi_i|^2\right)\right],
 \qquad B_y=e^{-say C_m}\diag_{k<m}(1+sh)^{(k+1)/2}.
\end{equation}
The least multiplicative constant in~\eqref{eq:single} over all
$u\in\Fock(\C)$ is $\|D_y L B_y\|^2$.
\end{lemma}

Appendix~\ref{app:one-mode} proves Lemma~\ref{lem:disk} (using the Bargmann
representation of Fock space) and shows that this constant is tight; note
that $C_m^m=0$, so $e^{-say C_m}$ is simply a polynomial of degree $<m$. For
each of the three tests, we choose $s\ge0$ and constants $\kappa_0\in\R$,
$\Delta_k\ge0$ satisfying
\begin{equation}\label{eq:disk}
 \|D_y L B_y\|^2\le e^{\kappa(y)}\quad(|y|\le d_{\max}),\qquad
 \kappa(y)=\kappa_0+\sum_k\Delta_k\ind_{\{|y|>d_k\}}.
\end{equation}
Whenever the optical test~\eqref{eq:test} passes, applying~\eqref{eq:single}
mode by mode yields a total exponent
\begin{equation}\label{eq:exponent}
 P=sn\tau+n\kappa_0+\sum_k\Delta_k N_k,
\end{equation}
after which we can drop the amplitude caps on the heterodyne side. (Using
just three amplitude thresholds already cuts the extra cost from large
$|Y_\nu|$ by more than two orders of magnitude for 64-QAM at $n=10^8$.) We
write $(s,\gamma,s_B)$ and $(P,P_E,P_B)$ for the score, energy, and Bob's
energy tests. Note that for Bob's energy test ($h=a=0$) the matrix simplifies
to $L$ itself, while for the energy test ($h=1,a=0$) choosing $\gamma=sh$
with the same symbol weights reduces it to the score matrix evaluated at
$y=0$.

\paragraph{2. Compatible Gaussian states.}
As in Ref.~\cite[Sec.~6.1 and App.~C.4]{GM}, the truncated $SU(2,2)$
Gaussian de Finetti theorem expresses a rotationally invariant purified state
as an integral over i.i.d.\ Gaussian states $\phi_\Lambda=\ket{\Lambda}^{\otimes n}$,
indexed by $2\times2$ matrices in
$\D_\eta=\{\Lambda\in\C^{2\times 2}:\Lambda\Lambda^\dagger\le\eta I\}$
($0<\eta<1$). By Ref.~\cite[App.~A.1]{GM}, measuring $\ket{\Lambda}$ by
heterodyne detection produces zero-mean Gaussian outcomes $(x,y)$ with second
moments
\begin{equation}\label{eq:abc}
 A=\E|x|^2=(G_A)_{00},\qquad B=\E|y|^2=(G_B)_{00},\qquad
 z=\E[\bar xy]=\overline{(G_A\Lambda)_{00}},
\end{equation}
where $G_A=(I-\Lambda\Lambda^\dagger)^{-1}$,
$G_B=(I-\Lambda^\dagger\Lambda)^{-1}$, and index $0$ denotes the physical
mode. Defining
\begin{equation}\label{eq:D}
 J_s=(1+sh)(1+s),\qquad
 D_s=1+s(B+hA-2a\Rea z)+s^2(h-a^2)(AB-|z|^2),
\end{equation}
we have $\E e^{-s\score(x,y)}=D_s^{-1}$. Because our change of variables
inside the Gaussian de Finetti integral (Appendix~\ref{app:change}) turns
$D_s^n$ into $J_s^2 D_s^{n-4}$ with no $O(n^4)$ de Finetti prefactor,
choosing tolerances $u,v\in\R$ lets us discard all Gaussian states outside
\begin{equation}\label{eq:domain}
 \G=\left\{\Lambda\in\D_\eta:\ 
 J_s^2 D_s^{n-4}<e^{P+u},\quad
 (1+s_B)^2(1+s_B B)^{n-4}<e^{P_B+v}\right\}.
\end{equation}

\paragraph{3. Smoothing bound on Eve's state.}
By Ref.~\cite[App.~A.1 and App.~A.2, Eq.~(A.7)]{GM}, for a single copy of
$\ket{\Lambda}$, Eve's average purifying state $\rho_\Lambda$ and her
conditional state $\rho_{\Lambda,y}$ given Bob's outcome $y$ have thermal
spectra with mean photon numbers
\begin{equation}\label{eq:occ}
 m_1=\tfrac12(e+A-B-1),\qquad m_2=\tfrac12(e-A+B-1),\qquad
 m_c=A-1-\frac{|z|^2}{B},
\end{equation}
where $e=\sqrt{(A+B-1)^2-4|z|^2}$. Write $r_i=m_i/(1+m_i)$ and
$H(r,p)=(1-r)^p/(1-r^p)$ ($p>0$). For any exponent $0<\theta<1$ and bounds
$0<r_+<1$, $0\le r_-\le r_c$ with $r_1,r_2\le r_+$, define
\begin{align}
 \mathcal H_\theta(\Lambda;r_+,r_-)
 &=\frac{H(r_1,1-\theta)H(r_2,1-\theta)H(r_c,1+\theta)}
        {1+c(r_+,\theta)\,d(r_-,\theta)},\label{eq:moment}\\
 c(r,\theta)&=\frac{(1-r)(1-r^\theta)}{r^\theta-r},\qquad
 d(r,\theta)=\frac{r}{1-r}-\frac{r^{1+\theta}}{1-r^{1+\theta}}.
 \label{eq:cd}
\end{align}
Here the numerator uses only the eigenvalues of $\rho_\Lambda$ and
$\rho_{\Lambda,y}$, while the denominator captures the overlap between their
eigenbases (strictly tightening the bound whenever $r_->0$). To apply the
security theorem, we need a single pair $R>0$ and $\delta\ge0$ such that
every compatible Gaussian state $\Lambda\in\G$ admits $(\theta,r_+,r_-)$
satisfying
\begin{equation}\label{eq:filter-test}
 R^{-\theta}\mathcal H_\theta(\Lambda;r_+,r_-)^n\le\delta
 \qquad\Longleftrightarrow\qquad
 \log_2 R\ge n\,\frac{\log_2\mathcal H_\theta}{\theta}
 +\frac{\log_2(1/\delta)}{\theta}\quad(\delta>0).
\end{equation}

\subsection{Finite-key security theorem and constellation size}

We adopt the standard composable security
definition~\cite{PortmannRenner22,TL17} in the form of
Ref.~\cite[Eq.~(4.1)]{GM}. Here $Q$ collects Eve's quantum system $E$
together with the full public transcript (including the accept/abort flag,
the hash seeds, and the verification tag whenever sent). Both the real and
ideal output states have trace one and coincide whenever the protocol aborts;
on acceptance, the unnormalised state has trace
$\Tr\rho_Q^{\acc}=\Prob(\acc)$, and security requires
\begin{equation}\label{eq:criterion}
 \tv{\rho_{\rm real}}{\rho_{\rm id}}
 =\tfrac12\left\|\rho_{K_AK_BQ}^{\acc}
 -2^{-\ell}\sum_{k\in\{0,1\}^\ell}\proj{k,k}\otimes\rho_Q^{\acc}\right\|_1
 \le\eps.
\end{equation}
Pick an integer photon-number cutoff $K\ge0$, a truncation parameter
$0<\eta<1$, and an integer $q\ge1$ (the number of orthogonal embeddings on
the purifying system), and set
\begin{equation}\label{eq:reduction-constants}
 q_E=\frac{e^{P_E}}{(1+\gamma)^{2n+K+1}},\qquad
 \cut=K+q-1,\qquad f_*=1-F(n,\cut,\eta),\qquad
 \Cq=\frac{T}{qf_*},
\end{equation}
where $T=\mathfrak m_{n,\eta}=O(n^4)$ is the total weight of the truncated
$SU(2,2)$ measure and $F(n,\cut,\eta)=\epsDF$ is the truncation error at
cutoff $\cut$ from Ref.~\cite[App.~C.1, Eq.~(C.1)]{GM} (so $C_1=\cDF$ is
the de Finetti reduction coefficient of Ref.~\cite{GM}). Define
\begin{align}
 \opt&=\log_2\!\left(\Cq\FA\frac R4\right),\label{eq:opt}\\
 \epsred&=2\sqrt{q_E}
 +2\sqrt{\frac{e^{-u}+e^{-v}}{f_*}+\Cq\FA\delta}.\label{eq:error}
\end{align}

\Needspace{11\baselineskip}
\begin{theorem}[Finite-key security]\label{th:main}
Consider the protocol of Section~\ref{sec:protocol} with its three optical
tests. Suppose the matrix bounds~\eqref{eq:disk} hold for all three tests,
$0<\eta<1$, $f_*>0$, and the smoothing bound~\eqref{eq:filter-test} holds on
the compatible region~\eqref{eq:domain} for some $R>0$ and $\delta\ge0$.
Then for any $\epsPA>0$ and any integer key length $\ell\ge0$ satisfying
\begin{equation}\label{eq:key}
 \ell\le 2n-t-r-\opt-2\log_2(1/\epsPA),
\end{equation}
every joint attack on the $n$-signal block satisfies
\begin{equation}\label{eq:security}
 \tv{\rho_{\rm real}}{\rho_{\rm id}}\le 2^{-r}+\epsred+\epsPA/2.
\end{equation}
\end{theorem}

Just as in Ref.~\cite[Theorem~4.1]{GM}, sending the reconciliation message
$\mathcal M_Z(Y)$ leaks no extra bits in~\eqref{eq:key}. Three new
improvements tighten the finite-key bound: in~\eqref{eq:error}, the de
Finetti prefactor $\Cq$ no longer multiplies $e^{-u}+e^{-v}$; our smooth
operator bound inserts a factor $1/4$ in~\eqref{eq:opt} (saving two bits);
and averaging $q$ orthogonal embeddings on the purifying system reduces the
de Finetti prefactor by roughly a factor of $q$ (from $C_1=\cDF$ to $\Cq$).
For instance, choosing $q=600\,000$ at $n=10^8$ barely changes $f_*$ while
reducing the prefactor by roughly $2^{19}$. This lets us relax $\delta$
by the same factor in~\eqref{eq:error}, which lowers $\log_2 R$ by roughly
$19/\theta$ bits in~\eqref{eq:filter-test}---saving more than $7\,000$
secret bits in our 64-QAM designs (where $\theta\approx 0.0025$).

\paragraph{Constellation scaling and asymptotic benchmark.}
At $10\,$km, $n=10^8$, and $\eps=10^{-10}$, our 64-QAM design with seven
amplitude thresholds (marked by the diamond in
Fig.~\ref{fig:qam-size-distance}) reaches roughly $92\%$ of the asymptotic
DBL rate~\cite[Eqs.~(3) and (14)]{DBL21} computed with the same
reconciliation leakage (rather than the ideal mutual information of
Ref.~\cite[Sec.~10.2]{DBL21}). Figure~\ref{fig:qam-size-distance} evaluates
reconciliation using the eight-dimensional reference information $I_8$ of
Ref.~\cite[Eq.~(E.2)]{GM}: at the same mean power, 256-QAM is already
virtually indistinguishable from 1024-QAM, and at $10\,$km its rate even
exceeds the earlier Gaussian-modulation example of Ref.~\cite[Table~1]{GM}
thanks to the tighter proof techniques introduced here. As before, all rates
are conditioned on the protocol accepting, so the expected throughput is
$\Prob(\acc)\ell/n$.

\begin{figure}[!t]
\centering
\includegraphics[width=\linewidth]{figures/qam-size.pdf}
\caption{\textbf{Constellation-size scaling at $n=10^8$ and
$\eps=10^{-10}$.} Left: numerical evaluations of Theorem~\ref{th:main} across
distance ($90\%$ eight-dimensional reconciliation); the diamond marks the
64-QAM benchmark with seven amplitude thresholds at $10\,$km
(Section~\ref{sec:discussion}). Right: incremental gain where both rates are
positive (moving from 64- to 256-QAM also raises the mean power from
$\approx 0.75$ to $\approx 1$ photon/signal).}
\label{fig:qam-size-distance}
\end{figure}
\FloatBarrier

\section{Detailed security proof}\label{sec:proof}

Section~\ref{sec:reduction} adapts the classical postprocessing argument
of Ref.~\cite[Sec.~5]{GM} to a discrete alphabet. The remaining steps
(Sections~\ref{sec:physical}--\ref{sec:distance}) construct the required
Gaussian reference before reconciliation.

\subsection{Reduction from a Gaussian reference}\label{sec:reduction}

Before reconciliation, the classical--quantum state of Alice's symbol string
$\word\in\A^n$, Bob's heterodyne record $y\in\C^n$, and Eve's system $E$ is
described by unnormalised density operators $\rho(y,\word)$ normalised so
that $\sum_{\word}\int\Tr\rho(y,\word)\,\dd\lambda_B(y)=1$, where
$\dd\lambda_B(y)=\dd^{2n}y/\pi^n$. Let
$\rho_{\pass}(y,\word)=\ind_{\pass_{\word}}(y)\rho(y,\word)$ restrict this
state to records passing the optical tests, write
$\|X\|_{1,\lambda}=\sum_{\word}\int\|X(y,\word)\|_1\,\dd\lambda_B(y)$ for
the total trace norm, and set $g_B(y)=B^{-n}e^{-\|y\|^2/B}$ for the
isotropic Gaussian density of variance $B$.

\Needspace{10\baselineskip}
\begin{proposition}[Gaussian reference]\label{prop:ref}
Under the hypotheses of Theorem~\ref{th:main}, for every joint attack there
exists an unnormalised classical--quantum state $\rhot(y,\word)$ of total
trace at most one such that
\begin{align}
 \|\rho_{\pass}-\rhot\|_{1,\lambda}&\le\epsred,\label{eq:gap}\\
 \sum_{\word}\rhot(y,\word)
 &\le 2^{\opt}\int_{\D_\eta}g_{B(\Lambda)}(y)\,\sigma_\Lambda\,
 \dd\nu(\Lambda)\qquad\text{for almost every }y,\label{eq:reference}
\end{align}
where $\nu=\mu/T$ is the normalised truncated $SU(2,2)$ measure on
$\D_\eta$, $B(\Lambda)$ is given by~\eqref{eq:abc}, and $\sigma_\Lambda$ is
a family of density operators on $E$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{th:main} from Proposition~\ref{prop:ref}]
The argument follows Ref.~\cite[Sec.~5]{GM}, replacing integration over $X$
by summation over Alice's symbol string $\word$. Let
$\ok=\acc\cap\{\widehat Z=Z\}$ be the event that the protocol accepts with
matching raw keys. Because Alice announces that her test passed before Bob
chooses the verification seed $V$, her guess $\widehat Z$ is independent of
$V$. By two-universality of $h_V$~\cite[Theorem~2]{TL17},
$\Prob(\acc\setminus\ok)\le 2^{-r}$, so the mismatch event contributes at
most $2^{-r}$ to~\eqref{eq:criterion} (combining $\rho_{\rm real}$ and
$\rho_{\rm id}$). On $\ok$, the test condition~\eqref{eq:certificate}
ensures $Y\in\pass_{\randword}$. Using~\eqref{eq:gap} to replace
$\rho_{\pass}$ by the Gaussian reference $\rhot$ in both $\rho_{\rm real}$
and $\rho_{\rm id}$ adds at most $\epsred/2$ to each, hence at most
$\epsred$ in total.

Now let $D_{z,c}=\{y\in\C^n:\mathcal M_z(y)=c\}$ be the set of all records
(before Bob's preliminary test $\mathcal B$) that yield message $c$ for raw
key $z$. By Ref.~\cite[Lemma~B.1]{GM},
$p_\Lambda(c):=\int_{D_{z,c}}g_{B(\Lambda)}(y)\,\dd\lambda_B(y)$ does not
depend on $z$, so
$S_c:=\int_{\D_\eta}p_\Lambda(c)\sigma_\Lambda\,\dd\nu(\Lambda)$ is also
independent of $z$ and satisfies $\sum_c\Tr S_c=1$. Just before privacy
amplification, let $Q_0$ combine Eve's system with the public transcript
$j=(c,S,v,\zeta)$ where $\zeta=h_v(Z)$, and let $X_{z,j}$ be Eve's
unnormalised state on $\ok$ constructed from $\rhot$. Dropping all
constraints except $Y\in D_{z,c}$ bounds $X_{z,j}$ by
$Q_j:=2^{\opt-2n}\Prob(V=v)S_c$, which sums to
$\sum_j\Tr Q_j\le 2^{\opt+t+r-2n}$. Therefore the min-entropy satisfies
$H_{\min}(Z\mid Q_0)_{\rhot^{\ok}}\ge 2n-\opt-t-r$. Applying the quantum
leftover hashing lemma~\cite{LHL} for infinite-dimensional side
information~\cite{BFS} as in Ref.~\cite[Sec.~5.3]{GM} adds at most
$\epsPA/2$ under~\eqref{eq:key}, and adding the three errors
gives~\eqref{eq:security}.
\end{proof}

It remains to prove Proposition~\ref{prop:ref}.

\subsection{Photon cutoff, trace capping, and virtual symmetrisation}
\label{sec:physical}

Let $\varpi$ be the joint state of Alice's $n$ modes, Bob's $n$ modes, and
Eve's system $E$ after Eve's attack acts on $n$ copies of the entangled
source~\eqref{eq:source}. Define the map $\mathcal L$ that applies Alice's
virtual measurement $(LP_m)^{\otimes n}$ to obtain $\word$, performs
heterodyne detection on Bob's modes, and keeps only passing records
$y\in\pass_{\word}$. By construction, $\mathcal L(\varpi)=\rho_{\pass}$.
Writing $m(X)=\sum_{\word}\int\Tr X(y,\word)\,\dd\lambda_B(y)$ for the total
trace, applying Lemma~\ref{lem:disk} mode by mode
(Appendix~\ref{app:one-mode}) gives, for any positive input $\omega$ and
each of the three tests,
\begin{equation}\label{eq:mass}
 m(\mathcal L(\omega))\le e^P\Tr[(Q_s\otimes I_E)\omega],\qquad
 Q_s=\int e^{-s\sum_\nu\score(x_\nu,y_\nu)}\proj{x,\bar y}\,
 \frac{\dd^{2n}x\,\dd^{2n}y}{\pi^{2n}}.
\end{equation}

For the energy test ($h=1,a=0$, parameter $\gamma$), phase integration
diagonalises $Q_\gamma$ with eigenvalue $(1+\gamma)^{-(2n+j)}$ on the
$j$-photon sector of $AB$. Letting $\Pi$ project onto at most $K$ photons
in $AB$ and setting $\varpi_K=\Pi\varpi\Pi$,~\eqref{eq:mass} gives
$m(\mathcal L((I-\Pi)\varpi(I-\Pi)))\le e^{P_E}(1+\gamma)^{-(2n+K+1)}=q_E$.
Unlike in Ref.~\cite{GM}, when $W$ is non-unitary the operator
$(LP_m)^{\otimes n}$ can slightly increase the trace, so intermediate states
such as $\mathcal L(\varpi_K)$ may have total trace above one. To keep our
approximations of trace at most one without altering $\rho_{\pass}$, we
define for any positive operator family $X$ its capped version
\begin{equation}\label{eq:cap}
 \widehat X=\frac{X}{\max\{1,m(X)\}^2}.
\end{equation}
Lemma~\ref{lem:cap} (Appendix~\ref{app:cap}) plays the role of the
gentle-measurement lemma for capped states: a squared-amplitude difference
$d$ produces a trace-norm distance at most $2\sqrt d$ after capping,
yielding
\begin{equation}\label{eq:cutoff}
 \|\rho_{\pass}-\widehat{\mathcal L(\varpi_K)}\|_{1,\lambda}
 \le 2\sqrt{q_E}.
\end{equation}

Set $V_U=\Gamma(U)\otimes\Gamma(\bar U)$ on $AB$, so that
$V_U\ket{x,\bar y}=\ket{Ux,\overline{Uy}}$. Just as in
Ref.~\cite[Sec.~6.1 and App.~C.3]{GM}, Carath\'eodory's theorem writes the
Haar-averaged optical state $\bar\varpi_{AB}$ of $\Tr_E\varpi_K$ as a finite
mixture over rotations $(p_j,U_j)$. Let $\psi$ be the symmetric
$(V_U\otimes\overline{V_U})$-invariant purification of $\bar\varpi_{AB}$ on
$AB E_0$ (with $\|\psi\|^2=\Tr\varpi_K\le 1$ and at most $K$ photons on each
of $AB$ and $E_0$). By Uhlmann's theorem (as in Ref.~\cite[App.~C.3]{GM}),
there is a family of completely positive maps $(\Phi_j)$ from $E_0$ to $E$
that recover each rotated term
$p_j(V_{U_j}\otimes I_E)\varpi_K(V_{U_j}^\dagger\otimes I_E)$ from
$\proj{\psi}$. Extending the maps $(\Phi_j)$ on the orthogonal complement of
$\supp(\Tr_{AB}\proj{\psi})$ so that $\sum_j\Phi_j$ is trace-preserving
(for instance, by outputting a fixed state on $E$) ensures that the adjoint
operators $E_j:=\Phi_j^*(I_E)$ form a POVM ($\sum_j E_j=I_{E_0}$).

Because Alice's discrete measurement is not invariant under $U(n)$, we undo
each rotation $U_j$ on the measurement vectors rather than on the classical
data. Define $\ket{l_{\word}}=((LP_m)^\dagger)^{\otimes n}\ket{\word}$, let
$b_j(\chi;\word,y)$ be the vector on $E_0$ obtained by projecting a state
$\chi$ on $AB E_0$ onto $V_{U_j}(\ket{l_{\word}}\otimes\ket{\bar y})$, and
set
\begin{equation}\label{eq:rec}
 \mathcal L_{\rm rec}(\chi)(y,\word)
 =\ind_{\pass_{\word}}(y)\sum_j\Phi_j\bigl(\proj{b_j(\chi;\word,y)}\bigr).
\end{equation}
By construction, $\mathcal L_{\rm rec}(\psi)=\mathcal L(\varpi_K)$. Applying
\eqref{eq:mass} to each term $j$ on the \emph{unrotated} records and then
changing variables $(x,y)\mapsto(U_jx,U_jy)$ on the heterodyne side uses
$V_{U_j}Q_s V_{U_j}^\dagger=Q_s$ and $\sum_j E_j=I_{E_0}$ to give a single
bound independent of the number of terms in the Carath\'eodory mixture:
\begin{equation}\label{eq:common}
 m(\mathcal L_{\rm rec}(\chi))
 \le e^P\sum_j\langle\chi,(Q_s\otimes E_j)\chi\rangle
 =e^P\langle\chi,(Q_s\otimes I_{E_0})\chi\rangle.
\end{equation}

\subsection{Averaging orthogonal embeddings on \texorpdfstring{$E_0$}{E0}}\label{sec:copies}

By Ref.~\cite[Lemma~C.1]{GM} at cutoff $\cut=K+q-1$ (with
$\dd\mu=T\,\dd\nu$), every $(V_U\otimes\overline{V_U})$-invariant vector
$v$ of total photon number $\le 2\cut$ has a coherent-state expansion
\begin{equation}\label{eq:frame}
 v=\int_{\D_\eta}g(\Lambda)\phi_\Lambda\,\dd\mu(\Lambda),\qquad
 \int_{\D_\eta}|g|^2\,\dd\mu\le\frac{\|v\|^2}{f_*}.
\end{equation}
Since $Q_s\otimes I_{E_0}$ in~\eqref{eq:common} does not act on $E_0$, we
can reduce the squared norm of the expansion coefficients by a factor $1/q$
by averaging $q$ orthogonal embeddings of $\psi$ inside $E_0$.

Appendix~\ref{app:shift} constructs an isometry $S$ on $E_0$ that commutes
with $\overline{V_U}$ and raises the photon number in $E_0$ by two. Setting
$P_0=I-SS^\dagger$, $W_{ab}=S^a P_0(S^\dagger)^b$, and
$v_{ba}=(I\otimes W_{ba})\psi$ ($0\le b<q$, $0\le a\le K$), each $v_{ba}$
is invariant with total photon number $\le 2(K+q-1)=2\cut$, and
Appendix~\ref{app:shift} gives
\begin{equation}\label{eq:copies}
 \sum_{a=0}^K\|v_{ba}\|^2\le\|\psi\|^2,\qquad
 \sum_{a=0}^K(I\otimes W_{ab})v_{ba}=\psi
 \qquad(0\le b<q).
\end{equation}
Averaging these $q$ decompositions and expanding each $v_{ba}/q$ via
\eqref{eq:frame} with coefficient $g_{ab}$ gives
$\psi=\int_{\D_\eta}\sum_{a,b}g_{ab}(\Lambda)(I\otimes W_{ab})\phi_\Lambda\,\dd\mu$,
with $\int_{\D_\eta}\sum_{a,b}|g_{ab}|^2\,\dd\mu\le 1/(qf_*)$. Grouping the
$E_0$ operators into
$\beta(\Lambda)=(\sum_{a,b}|g_{ab}(\Lambda)|^2)^{1/2}$ and
$M_\Lambda=\beta(\Lambda)^{-1}\sum_{a,b}g_{ab}(\Lambda)W_{ab}$ whenever
$\beta>0$ (and $0$ otherwise), Appendix~\ref{app:shift} shows that
$\|M_\Lambda\|\le 1$, so
\begin{equation}\label{eq:synthesis}
 \psi=\int_{\D_\eta}\beta(\Lambda)(I\otimes M_\Lambda)\phi_\Lambda\,\dd\mu,
 \qquad \int_{\D_\eta}\beta^2\,\dd\mu\le\frac{1}{qf_*}.
\end{equation}

\subsection{Discarding incompatible Gaussian states}
\label{sec:excluded}

For any region $\mathcal S\subseteq\D_\eta$, write $\psi_{\mathcal S}$ for
the integral~\eqref{eq:synthesis} restricted to $\mathcal S$ and
$\wmeas(\mathcal S)=\int_{\mathcal S}\beta^2\,\dd\mu$. A change of
variables inside the $SU(2,2)$ integral (Appendix~\ref{app:change}) shows
that for any square-integrable function $g$ on $\D_\eta$,
\begin{equation}\label{eq:transfer-use}
 \left\|(Q_s^{1/2}\otimes I)\int_{\mathcal S}g\phi_\Lambda\,\dd\mu\right\|^2
 \le\int_{\mathcal S}\frac{|g|^2}{J_s^2 D_s^{n-4}}\,\dd\mu.
\end{equation}
If every $\Lambda\in\mathcal S$ fails the score condition
in~\eqref{eq:domain}, this is at most
$e^{-P-u}\int_{\mathcal S}|g|^2\,\dd\mu$. Expanding $\beta M_\Lambda$ back
into $\sum_{a,b}g_{ab}W_{ab}$, commuting $Q_s^{1/2}\otimes I$ past
$I\otimes W_{ab}$, and using orthogonality in $a$ with Cauchy--Schwarz over
$0\le b<q$ gives $\|\sum_{a,b}(I\otimes W_{ab})z_{ab}\|^2\le
q\sum_{a,b}\|z_{ab}\|^2$, whence~\eqref{eq:common} and~\eqref{eq:transfer-use}
yield $m(\mathcal L_{\rm rec}(\psi_{\mathcal S}))\le q e^{-u}\wmeas(\mathcal S)$
(and $q e^{-v}\wmeas(\mathcal S)$ for Bob's energy condition). Splitting the
discarded region $\G^c=\D_\eta\setminus\G$ into two disjoint
parts---$\mathcal S_1$, where the score inequality in~\eqref{eq:domain}
fails, and $\mathcal S_2=\G^c\setminus\mathcal S_1$, where Bob's inequality
fails---the triangle
inequality for $\sqrt{m(\mathcal L_{\rm rec}(\cdot))}$ and Cauchy--Schwarz
yield
\begin{equation}\label{eq:bad}
 m(\mathcal L_{\rm rec}(\psi-\psi_\G))
 \le q\Bigl(\sqrt{e^{-u}\wmeas(\mathcal S_1)}
 +\sqrt{e^{-v}\wmeas(\mathcal S_2)}\Bigr)^2
 \le q(e^{-u}+e^{-v})\wmeas(\G^c).
\end{equation}
Notice that the factor $q$ here cancels the $1/q$ in $\wmeas(\G^c)$, and the
$O(n^4)$ prefactor $T$ never appears.

\subsection{Smoothing Eve's state and trace-distance bound}
\label{sec:filter}\label{sec:distance}

Fix a Gaussian state $\phi_\Lambda$. When Bob obtains outcome $y$ (with
probability density $g_B(y)$), the normalised post-measurement vector on
$A E_0$ can be represented as an operator $A_{\Lambda,y}$ from Alice's
conjugate space to $E_0$ (whose singular-value decomposition is the Schmidt
decomposition across $A$ and $E_0$); Eve's conditional and average purifying
states are then $\rho_{\Lambda,y}=A_{\Lambda,y}A_{\Lambda,y}^\dagger$ and
$\rho_\Lambda=\int g_B(y)\rho_{\Lambda,y}\,\dd\lambda_B(y)$.
Appendix~\ref{app:filter} constructs a smoothed operator $F_{\Lambda,y}$
such that, for every $\Lambda\in\G$,
\begin{equation}\label{eq:filter-props}
 F_{\Lambda,y}F_{\Lambda,y}^\dagger\le\frac R4\,\rho_\Lambda,\qquad
 \int g_B(y)\|A_{\Lambda,y}-F_{\Lambda,y}\|_{\HS}^2\,\dd\lambda_B(y)
 \le\delta.
\end{equation}
Replacing $A_{\Lambda,U_jy}$ by $F_{\Lambda,U_jy}$ \emph{before} applying
$M_\Lambda$ and integrating coherently over $\G$ (Fig.~\ref{fig:order})
defines the smoothed vectors and our Gaussian reference state:
\begin{align}
 b'_j(\word,y)&=\ind_{\pass_{\word}}(y)\int_\G T\beta(\Lambda)
 \sqrt{g_B(y)}\,M_\Lambda F_{\Lambda,U_jy}
 \overline{\Gamma(U_j)l_{\word}}\,\dd\nu(\Lambda),\label{eq:branch}\\
 Y'(y,\word)&=\sum_j\Phi_j\bigl(\proj{b'_j(\word,y)}\bigr),\qquad
 \rhot=\widehat{Y'}.\label{eq:candidate}
\end{align}
Replacing $F$ by $A$ here recovers the unsmoothed vector
$\ind_{\pass_{\word}}(y)b_j(\psi_\G;\word,y)$ (technical integrability
checks are deferred to Appendix~\ref{sec:continuous}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
  x=1mm,y=1mm,every node/.style={text=diagink},
  state/.style={draw=diagblue!60,fill=diagblue!5,rounded corners=1.4mm,
    line width=.65pt,minimum width=46mm,minimum height=7.2mm,
    inner sep=1.4mm,align=center,font=\small},
  proofstate/.style={state,draw=diagsienna!70,fill=diagsienna!6,dashed},
  op/.style={anchor=west,align=flush left,text width=98mm,
    font=\footnotesize,inner sep=0pt},
  flow/.style={-{Stealth[length=1.8mm,width=1.4mm]},draw=diagblue!75,line width=.7pt}]
\node[state] (a) at (24,0) {$A_{\Lambda,U_jy}$};
\node[proofstate] (b) at (24,-11.5) {$F_{\Lambda,U_jy}$};
\node[proofstate] (c) at (24,-23) {$M_\Lambda F_{\Lambda,U_jy}$};
\node[proofstate] (d) at (24,-34.5) {$b'_j(\word,y)$};
\node[state] (e) at (24,-46) {$\sum_j\Phi_j(\proj{b'_j(\word,y)})$};
\draw[flow] (a) -- (b);
\node[op] at (51,-5.75) {Replace $A_{\Lambda,U_jy}$ by the smoothed operator $F_{\Lambda,U_jy}$ using Eve's average state $\rho_\Lambda$.};
\draw[flow] (b) -- (c);
\node[op] at (51,-17.25) {Apply the averaging operator $M_\Lambda$ ($\|M_\Lambda\|\le 1$) on $E_0$.};
\draw[flow] (c) -- (d);
\node[op] at (51,-28.75) {Apply to the rotated symbol vector $\overline{\Gamma(U_j)l_{\word}}$ and integrate \emph{coherently} over $\Lambda\in\G$.};
\draw[flow] (d) -- (e);
\node[op] at (51,-40.25) {Form $\proj{b'_j(\word,y)}$, apply $\Phi_j$, and sum \emph{incoherently} over the Carath\'eodory terms $j$.};
\end{tikzpicture}
\caption{\textbf{Order of operations at fixed $(\word,y)$.}
The integral over Gaussian states is coherent, whereas the sum over
Carath\'eodory terms $j$ is incoherent; smoothing ($A\to F$) must act before
applying $M_\Lambda$.}
\label{fig:order}
\end{figure}

\paragraph{Operator bound~\eqref{eq:reference}.}
Since $\int_\G(T\beta)^2\,\dd\nu=T\wmeas(\G)\le T/(qf_*)=\Cq$,
Cauchy--Schwarz gives
\[
 \proj{b'_j(\word,y)}\le\Cq\int_\G g_B(y)\,M_\Lambda F_{\Lambda,U_jy}
 \proj{\overline{\Gamma(U_j)l_{\word}}}F_{\Lambda,U_jy}^\dagger
 M_\Lambda^\dagger\,\dd\nu(\Lambda).
\]
Dropping $\ind_{\pass_{\word}}(y)$, summing over $\word$ via
$\sum_{\word}\proj{l_{\word}}\le\FA I$, and applying~\eqref{eq:filter-props}
bounds the integrand by $\FA(R/4)g_B(y)\,M_\Lambda\rho_\Lambda M_\Lambda^\dagger$.
Because $\|M_\Lambda\|\le 1$, we have
$\Tr(M_\Lambda\rho_\Lambda M_\Lambda^\dagger)\le 1$, so
$\omega_\Lambda=M_\Lambda\rho_\Lambda M_\Lambda^\dagger
+\bigl(1-\Tr(M_\Lambda\rho_\Lambda M_\Lambda^\dagger)\bigr)\rho_\Lambda$
is a valid density operator, and hence so is
$\sigma_\Lambda=\sum_j\Phi_j(\omega_\Lambda)$ on $E$. Applying $\Phi_j$,
summing over $j$, and extending the integral to $\D_\eta$ proves
\eqref{eq:reference}.

\paragraph{Trace-distance bound~\eqref{eq:gap}.}
Write $\Delta_{\Lambda,y}=A_{\Lambda,y}-F_{\Lambda,y}$ and apply
Cauchy--Schwarz to the difference between the unsmoothed and smoothed
vectors in~\eqref{eq:branch}, keeping the factor $T\wmeas(\G)$. Applying
$E_j^{1/2}$, dropping $\ind_{\pass_{\word}}$, summing over $\word$ using
$\sum_{\word}\proj{l_{\word}}\le\FA I$, changing variables $y\mapsto U_jy$
in each term $j$, and invoking $\sum_j E_j=I_{E_0}$ and $\|M_\Lambda\|\le 1$
bounds the integrated squared difference by
\begin{align*}
 T\wmeas(\G)\FA\int_\G\int g_B(y)\sum_j
 &\|E_j^{1/2}M_\Lambda\Delta_{\Lambda,y}\|_{\HS}^2\,\dd\lambda_B(y)\,\dd\nu\\
 &\le T\wmeas(\G)\FA\int_\G\int g_B(y)\|\Delta_{\Lambda,y}\|_{\HS}^2
 \,\dd\lambda_B(y)\,\dd\nu
 \le T\FA\delta\,\wmeas(\G).
\end{align*}
Combining the photon-cutoff bound~\eqref{eq:cutoff} with
Lemma~\ref{lem:cap} applied to both the discarded-state
bound~\eqref{eq:bad} and the smoothing error above, then using the triangle
inequality, Cauchy--Schwarz, and $\wmeas(\G^c)+\wmeas(\G)\le 1/(qf_*)$, we
obtain
\begin{align*}
 \tfrac12\|\rho_{\pass}-\rhot\|_{1,\lambda}
 &\le\sqrt{q_E}+\sqrt{q(e^{-u}+e^{-v})\wmeas(\G^c)}
 +\sqrt{T\FA\delta\,\wmeas(\G)}\\
 &\le\sqrt{q_E}+\sqrt{\frac{q(e^{-u}+e^{-v})+T\FA\delta}{qf_*}}
 =\tfrac12\epsred,
\end{align*}
proving Proposition~\ref{prop:ref} and hence Theorem~\ref{th:main}.
\hfill$\square$

\section{Discussion and formal verification}\label{sec:discussion}

By transferring the rotational symmetry of the quadratic score through a
sharp one-mode inequality, we have extended Ref.~\cite{GM} to arbitrary
finite constellations while keeping Alice's symbols for decoding.

\paragraph{Approaching Gaussian modulation and the asymptotic DBL rate.}
First, approximating Gaussian modulation by large finite constellations has
been studied for classical and bosonic channels~\cite{WV10,LRS16} and
CVQKD~\cite{KGW21,DA23}, yet naive $n$-copy trace-distance bounds on the
quantum states grow linearly with $n$~\cite[Eq.~(15)]{Lupo20}, and the
classical discrete and Gaussian distributions have disjoint supports. In our
proof, the alphabet size $m$
never enters the de Finetti parameters $T$ or $f_*$, so approaching the
Gaussian limit as $m\to\infty$ requires only controlling $L$,~\eqref{eq:disk},
and the decoder.

A second question is the limit $n\to\infty$ at fixed $m$. For any fixed
$\Lambda$, differentiating~\eqref{eq:moment} at $\theta=0$ shows that the
denominator contributes only $O(\theta^2)$ in logarithm, giving
\[
 \lim_{\theta\downarrow0}\frac{\log_2\mathcal H_\theta}{\theta}
 =g(m_1)+g(m_2)-g(m_c),\qquad
 g(x)=(x+1)\log_2(x+1)-x\log_2 x\ \ (g(0)=0),
\]
which is precisely the Gaussian Holevo information of that
component~\cite[Eq.~(3)]{DBL21}. Turning this pointwise limit into a proof
that our finite-key rate converges to the asymptotic DBL rate at fixed $m$
would also require controlling the full compatible region $\G$, the
comparison cost $\kappa(y)$, and the reconciliation leakage as $n\to\infty$.

\paragraph{Gaussian modulation and practical extensions.}
The change of variables in parameter estimation, the smooth operator bound
on Eve's state, and the orthogonal-embedding trick on $E_0$ apply just as
well to Gaussian modulation~\cite{GM}, whose Table~1 predates these
refinements.

The choice of constellation can draw on probabilistic shaping in optical
communications~\cite{Gha17,Jar18} and CVQKD~\cite{Rou24}. Practical
reconciliation~\cite{Rec23}---using multiedge low-density parity-check codes
developed for Gaussian modulation~\cite{Mil18,Man21} or soft-decoding schemes
such as that of Origlia, Parente and Secondini~\cite{OPS26} (instead of the
multidimensional scheme used here)---must also certify~\eqref{eq:certificate}
with high acceptance probability. Further work could incorporate trusted
detector noise~\cite{LL20}, finite-range, finite-precision heterodyne
detection~\cite{LO22}, and postselection~\cite{KP22}.

\paragraph{Scope of the Lean~4 formalisation.}
Alongside recent formal verification of finite-key BB84 in
Rocq~\cite{DJZZ26}, our Lean~4.33.1~\cite{Lean4} development builds on
Ref.~\cite[App.~F]{GM}
(\mbox{\url{https://github.com/aleverrier/dm-cvqkd}},
commit~\href{https://github.com/aleverrier/dm-cvqkd/tree/e5494b5467b6fa07980dbcdc03ee4e838f9ba84f}{\texttt{e5494b5467b6}}),
adding $202$ discrete-modulation files to $313$ shared files built on
Mathlib~\cite{Mathlib} and Physlib QuantumInfo~\cite{Physlib,MLS25}. The
main theorems (\lcode{Tests.refined_security} for~\eqref{eq:moment} and
\lcode{Tests.radial_covariance_security} for~\eqref{eq:exactmoment}) verify
composable security for continuous heterodyne measurements, an arbitrary
separable Hilbert space for Eve, any decoder, and all abort events, using
only Lean's three standard axioms (\lcode{propext}, \lcode{Classical.choice},
\lcode{Quot.sound}). The plotted curves are floating-point evaluations of
Theorem~\ref{th:main}; two further Lean theorems
(\lcode{Tests.three_radius_ledger} and \lcode{Tests.seven_radius_ledger})
verify the 64-QAM key rates at $n=10^8$ and $\eps=10^{-10}$ (including the
diamond in Fig.~\ref{fig:qam-size-distance}) assuming~\eqref{eq:disk} and
\eqref{eq:filter-test}, while certifying those bounds and honest acceptance
for concrete constellations remains open.

\paragraph{AI disclosure.}
Anthony Leverrier proposed and directed the project, suggesting the use of
rotational symmetry in parameter estimation despite the finite constellation.
OpenAI's AI assistant developed the proof, carried out the Lean~4
formalisation, and drafted the manuscript, with additional AI assistance in
subsequent editing. Theorem~\ref{th:main} is independently verified by the
Lean kernel as documented above.

\clearpage
\phantomsection
\pdfbookmark[1]{References}{bibliography}

\clearpage
\appendix
\section{Optical comparison and Gaussian de Finetti bounds}
\label{app:optical}

This appendix proves the four optical and de Finetti lemmas used in
Section~\ref{sec:proof}, citing Ref.~\cite[App.~C]{GM} for the truncated
$SU(2,2)$ coherent-state expansion itself.

\subsection{Proof of Lemma~\ref{lem:disk} and extension to \texorpdfstring{$n$}{n} modes}
\label{app:one-mode}

Fix $y\in\C$, $s\ge0$, and real $a,h$ with $h\ge a^2$. Set $w_y=say$.
For any one-mode vector $u\in\Fock(\C)$, let
$G(z)=\sum_{k\ge0}u_k z^k/\sqrt{k!}$ be its Bargmann representation~\cite{Bar61}, so
$\langle x|u\rangle=e^{-|x|^2/2}G(\bar x)$. Completing the square gives
\[
 e^{s|y|^2-s\score(x,y)}|\langle x|u\rangle|^2
 =e^{-(1+sh)|x|^2}\bigl|e^{w_y\bar x}G(\bar x)\bigr|^2.
\]
Let $(c_k)_{k\ge0}$ be the coefficients of $e^{w_y z}G(z)$ in the
normalised monomial basis $z^k/\sqrt{k!}$. Integrating first over the phase
of $x$ and then over $|x|^2$ yields
\begin{equation}\label{eq:bargmann}
 e^{s|y|^2}\int_\C e^{-s\score(x,y)}|\langle x|u\rangle|^2\,
 \frac{\dd^2x}{\pi}
 =\sum_{k\ge0}(1+sh)^{-(k+1)}|c_k|^2
 \ge\|B_y^{-1}P_m u\|^2,
\end{equation}
because multiplication by $z$ acts on the first $m$ coefficients as the
truncated creation matrix $C_m$, so the first $m$ entries of $(c_k)$ equal
$e^{w_y C_m}P_m u$, and applying the diagonal weights $(1+sh)^{-(k+1)/2}$
gives the matrix order in~\eqref{eq:matrices}.

Equality holds for any prescribed $z=P_m u\in\C^m$: let $Q$ be the
polynomial of degree $<m$ with coefficient vector $e^{w_y C_m}z$ and set
$G(t)=e^{-w_y t}Q(t)$. Then $G$ lies in Bargmann--Fock space, its first $m$
coefficients are $e^{-w_y C_m}e^{w_y C_m}z=z$, and $c_k=0$ for all
$k\ge m$. On the other hand, multiplying the left side of~\eqref{eq:single}
by $e^{s|y|^2}$ gives $\|D_y L z\|^2$. The sharp constant is therefore
\[
 \sup_{z\ne0}\frac{\|D_y L z\|^2}{\|B_y^{-1}z\|^2}=\|D_y L B_y\|^2,
\]
proving Lemma~\ref{lem:disk} (including $h=0$, where $a=0$).

\paragraph{Why naive truncation fails, and lifting to $n$ modes.}
Write $H_y$ for the positive operator defined by the integral on the left
side of~\eqref{eq:bargmann} (without $e^{s|y|^2}$), and $Jz$ for the
equality vector constructed above. Polarising~\eqref{eq:bargmann} shows that
$H_y X=P_m^\dagger$ is solved uniquely by $X=e^{s|y|^2}J B_y B_y^\dagger$,
so $P_m H_y^{-1}P_m^\dagger=e^{s|y|^2}B_y B_y^\dagger$. This explains why
simply truncating $H_y$ to the first $m$ Fock states and inverting
$P_m H_y P_m^\dagger$ gives the wrong constant whenever $w_y\ne0$.

Because~\eqref{eq:single} is an operator inequality on Alice's mode,
tensoring with the identity on any auxiliary system preserves the exact same
constant $\|D_y L B_y\|^2$. Applying~\eqref{eq:single} mode by mode on
Alice's $n$ modes at fixed $y\in\C^n$, inserting
$1\le e^{sn\tau-s\sum_\nu\score(X_\nu,Y_\nu)}$ on passing records, bounding
the product of constants by $e^{n\kappa_0+\sum_k\Delta_k N_k}$ via
\eqref{eq:disk}--\eqref{eq:exponent}, enlarging the sum to all $\word$, and
integrating over Bob's heterodyne outcomes proves~\eqref{eq:mass} for all
positive inputs $\omega$.

\Needspace{8\baselineskip}
\subsection{Capped trace-distance bound}\label{app:cap}

\begin{lemma}\label{lem:cap}
Let $X,Y,C$ be positive operator-valued densities on the record space
such that for all real $\alpha,\beta$,
\begin{equation}\label{eq:pair}
 P(\alpha,\beta):=\alpha\beta C+\alpha(\alpha-\beta)X
 +\beta(\beta-\alpha)Y\ge0.
\end{equation}
Then $\|\widehat X-\widehat Y\|_{1,\lambda}\le 2\sqrt{m(C)}$ under the
capping convention~\eqref{eq:cap}.
\end{lemma}

Condition~\eqref{eq:pair} holds for rank-one densities $X=\proj{\psi}$,
$Y=\proj{\varphi}$, $C=\proj{\psi-\varphi}$ (where
$P(\alpha,\beta)=\proj{\alpha\psi-\beta\varphi}$), and for a projection
$\Pi$ on a positive input $\omega$ with $X=\omega$, $Y=\Pi\omega\Pi$,
$C=(I-\Pi)\omega(I-\Pi)$ (where
$P(\alpha,\beta)=(\alpha I-\beta\Pi)\omega(\alpha I-\beta\Pi)$); it is
preserved by positive maps, sums, and integrals.

\begin{proof}
Set $\alpha=1/\max(1,m(X))$ and $\beta=1/\max(1,m(Y))$. Since
$\alpha\beta\le 1$ and $(\alpha-\beta)(\alpha m(X)-\beta m(Y))\le 0$ (since
$1/\max(1,t)$ decreases while $\min(1,t)$ increases),
$m(P(\alpha,\beta))\le m(C)$. Putting $N=\alpha^2 X-\beta^2 Y=\widehat X-\widehat Y$,
for every $\sigma>0$ we have
$P(\alpha,\beta)+\sigma^2 P(\alpha,-\beta)\pm 2\sigma N
=P(\alpha(1\pm\sigma),\beta(1\mp\sigma))\ge0$.
Because a positive operator dominating $\pm N$ bounds $\|N\|_1$ by its
trace, integrating and noting
$P(\alpha,-\beta)+P(\alpha,\beta)=2(\alpha^2 X+\beta^2 Y)$ (of total trace
at most $4$) gives $2\sigma\|N\|_{1,\lambda}\le m(C)+4\sigma^2$. Taking
$\sigma=\sqrt{m(C)}/2$ (or $\sigma\downarrow0$ if $m(C)=0$) concludes.
\end{proof}

\subsection{Orthogonal shift on \texorpdfstring{$E_0$}{E0}}\label{app:shift}

In Bargmann coordinates $(z_{\nu0},z_{\nu1})_{\nu=1}^n$ on $E_0$, the two
sets of $n$ modes transform under $U$ and $\bar U$, so the polynomial
$p(z)=\sum_{\nu=1}^n z_{\nu0}z_{\nu1}$ is $\overline{V_U}$-invariant. On
each finite-dimensional subspace of homogeneous degree $h$, multiplication
by $p$ defines an injective map $T_h$ into degree $h+2$ that commutes with
$\overline{V_U}$. Normalising it via $S_h=T_h(T_h^\dagger T_h)^{-1/2}$ gives
an isometry commuting with $\overline{V_U}$ whose images for different $h$
are mutually orthogonal; taking $S=\bigoplus_h S_h$ therefore yields an
isometry commuting with $\overline{V_U}$ that raises the photon number in
$E_0$ by two.

With $P_0=I-SS^\dagger$, we have $P_0 S=0$, whence
$W_{ab}=S^a P_0(S^\dagger)^b$ satisfy $W_{ab}^\dagger=W_{ba}$,
$W_{ab}W_{cd}=\delta_{bc}W_{ad}$, and
$\sum_{a=0}^K W_{aa}=I-S^{K+1}(S^\dagger)^{K+1}$. Since $S$ increases
degree by $2$, $(S^\dagger)^{K+1}$ annihilates every state in $E_0$ with
at most $K$ photons, yielding~\eqref{eq:copies}. Finally, for any $x,y\in E_0$,
\[
 \sum_{a,b}|\langle y,W_{ab}x\rangle|^2
 \le\sum_{a,b}\|P_0(S^\dagger)^a y\|^2\|P_0(S^\dagger)^b x\|^2
 \le\|y\|^2\|x\|^2,
\]
so Cauchy--Schwarz gives $\|\sum_{a,b}c_{ab}W_{ab}\|^2\le\sum_{a,b}|c_{ab}|^2$,
proving $\|M_\Lambda\|\le 1$ in~\eqref{eq:synthesis}.

\subsection{Change of variables for \texorpdfstring{$SU(2,2)$}{SU(2,2)} coherent states}
\label{app:change}

We use the resolution of the identity for $SU(p,q)$ coherent
states~\cite[Theorem~3]{SU}, with $p=q=2$. In the conventions of
Ref.~\cite[App.~C.4]{GM}, on
$\D=\{\Lambda\in\C^{2\times 2}:\Lambda\Lambda^\dagger<I\}$ with
$\Delta(\Lambda)=\det(I-\Lambda\Lambda^\dagger)$,
$a_n=(n-1)(n-2)^2(n-3)$, and invariant measure
$\dd\mu(\Lambda)=\pi^{-4}a_n\Delta(\Lambda)^{-4}\dd^8\Lambda$, the
normalised $SU(2,2)$ coherent states
$\phi_\Lambda=\Delta(\Lambda)^{n/2}\exp\bigl(\sum_{i,j=0}^1\Lambda_{ij}
\sum_{\nu=1}^n a_{\nu i}^\dagger b_{\nu j}^\dagger\bigr)\ket0$ resolve the
identity on the $(V_U\otimes\overline{V_U})$-invariant subspace up to any
finite photon number $l$:
$\int_\D P_{\le l}\proj{\phi_\Lambda}P_{\le l}\,\dd\mu=P_{\le l}$
($n\ge 4$), where $P_{\le l}$ projects onto that invariant subspace. Taking
$l\to\infty$ gives
$\int_\D|\langle z,\phi_\Lambda\rangle|^2\,\dd\mu\le\|z\|^2$ for any vector
$z$~\cite{AAG93} (since $\phi_\Lambda$ itself lies in the invariant
subspace), and by duality,
\begin{equation}\label{eq:bessel}
 \left\|\int_\D g(\Lambda)\phi_\Lambda\,\dd\mu\right\|^2
 \le\int_\D|g|^2\,\dd\mu\qquad(g\in L^1(\mu)\cap L^2(\mu)).
\end{equation}

To prove~\eqref{eq:transfer-use}, set $u_1=(1+sh)^{-1/2}$,
$u_2=(1+s)^{-1/2}$, and define the affine map
\[
 \mathcal T(\Lambda)=\diag(u_1,1)(\Lambda+sa E_{00})\diag(u_2,1),
\]
where $(E_{00})_{00}=1$ and all other entries are zero. Adding
$s\bigl(\begin{smallmatrix}h&-a\\-a&1\end{smallmatrix}\bigr)$ to the
physical $2\times2$ block of the inverse covariance matrix
$\bigl(\begin{smallmatrix}I&-\Lambda\\-\Lambda^\dagger&I\end{smallmatrix}\bigr)$
and conjugating by $\diag(u_1,1,u_2,1)$ produces the inverse covariance at
$\mathcal T(\Lambda)$, so $\mathcal T$ maps $\D$ into $\D$. The matrix
determinant lemma gives $J_s\Delta(\mathcal T(\Lambda))/\Delta(\Lambda)=D_s$
(with $J_s,D_s$ from~\eqref{eq:D}). Since $\mathcal T$ has real Jacobian
determinant $(u_1^2 u_2^2)^2=J_s^{-2}$, changing variables transforms the
measure as $\dd\mu(\mathcal T(\Lambda))=j(\Lambda)\dd\mu(\Lambda)$ with
\[
 j(\Lambda)=J_s^{-2}\left(\frac{\Delta(\Lambda)}{\Delta(\mathcal T(\Lambda))}\right)^4
 =\frac{J_s^2}{D_s^4}.
\]

Let $b_\Lambda(x,y)=(\bra{x,\bar y}_{AB}\otimes I_{E_0})\phi_\Lambda$.
Expanding the Bargmann series of $\phi_\Lambda$, the physical cross term
shifts by $sa u_1u_2\langle x,y\rangle$, the terms linear in the $E_0$
variables acquire factors $u_1,u_2$, and $(u_1u_2)^n\Delta(\Lambda)^{n/2}
=J_s^{-n/2}\Delta(\Lambda)^{n/2}=D_s^{-n/2}\Delta(\mathcal T(\Lambda))^{n/2}$,
giving the identity
\begin{equation}\label{eq:bra}
 (u_1u_2)^n\exp\!\left[-\tfrac s2\bigl(h\|u_1x\|^2+\|u_2y\|^2\bigr)
 +sa\langle u_1x,u_2y\rangle\right]b_\Lambda(u_1x,u_2y)
 =D_s^{-n/2}\,b_{\mathcal T(\Lambda)}(x,y).
\end{equation}
Integrating~\eqref{eq:bra} against $g(\Lambda)\dd\mu(\Lambda)$ over
$\mathcal S\subseteq\D_\eta$ and changing variables to
$\Lambda'=\mathcal T(\Lambda)$ replaces $g$ by the transformed weight
$(gD_s^{-n/2}/j)\circ\mathcal T^{-1}$ supported on $\mathcal T(\mathcal S)$.
The squared $L^2$ norm of the left side equals
$\|(Q_s^{1/2}\otimes I)\int_{\mathcal S}g\phi_\Lambda\,\dd\mu\|^2$, while
the coherent-state overlap on the right is an isometry, so applying
\eqref{eq:bessel} yields
\[
 \left\|(Q_s^{1/2}\otimes I)\int_{\mathcal S}g\phi_\Lambda\,\dd\mu\right\|^2
 \le\int_{\mathcal T(\mathcal S)}\left|\frac{gD_s^{-n/2}}{j}\right|_{\mathcal T^{-1}}^2
 \dd\mu
 =\int_{\mathcal S}\frac{|g|^2 D_s^{-n}}{j}\,\dd\mu
 =\int_{\mathcal S}\frac{|g|^2}{J_s^2 D_s^{n-4}}\,\dd\mu,
\]
proving~\eqref{eq:transfer-use}. All integrands lie in $L^1\cap L^2$ on the
compact set $\D_\eta$ and its image.

\section{Smoothed operator bound and conditional-covariance overlap}
\label{app:filter}

We construct the smoothed operator $F_{\Lambda,y}$ satisfying
\eqref{eq:filter-props} and prove the conditional-covariance bound
$M_\theta\le\mathcal H_\theta(\Lambda;r_+,r_-)$ used in
Section~\ref{sec:main}.

\subsection{Constructing the smoothed operator via a Sylvester equation}

Drop the labels $(\Lambda,y)$ for now. Let $A:G\to H$ be Hilbert--Schmidt
and $\rho\ge0$ be trace class on $H$, and set $S=R\rho$. For any
$\epsilon>0$, consider the Sylvester equation for $V_\epsilon:H\to G$,
\begin{equation}\label{eq:sylvester}
 V_\epsilon S+A^\dagger A V_\epsilon+\epsilon V_\epsilon=A^\dagger S.
\end{equation}
Writing $a=\|A^\dagger A\|$ and $b=\|S\|$, the map
$V\mapsto[V(bI-S)+(aI-A^\dagger A)V+A^\dagger S]/(a+b+\epsilon)$ is a strict
contraction (with factor at most $(a+b)/(a+b+\epsilon)<1$), so
\eqref{eq:sylvester} has a unique bounded solution $V_\epsilon$ depending
measurably on $(A,S)$, without needing to choose eigenbases.

To prove $V_\epsilon^\dagger V_\epsilon\le S/4$, set $V=V_\epsilon$.
Testing~\eqref{eq:sylvester} against $Vx$ and completing a square gives
\[
 \|Sx\|^2-4\Rea\langle Vx,VSx\rangle
 =\|2AVx-Sx\|^2+4\epsilon\|Vx\|^2.
\]
For fixed $x\in H$ and $\tau_0\ge0$, put $x(\tau_0)=e^{-\tau_0 S}x$ and
$f(\tau_0)=4\|Vx(\tau_0)\|^2-\langle x(\tau_0),Sx(\tau_0)\rangle$. Then
\[
 f'(\tau_0)=2\|2AVx(\tau_0)-Sx(\tau_0)\|^2+8\epsilon\|Vx(\tau_0)\|^2
 \ge 2\epsilon f(\tau_0),
\]
using $S\ge0$. If $f(0)>0$, then $f(\tau_0)\ge f(0)e^{2\epsilon\tau_0}\to\infty$,
contradicting boundedness of $f$ (since $\|e^{-\tau_0 S}\|\le 1$). Thus
$f(0)\le 0$ for all $x$, i.e., $V_\epsilon^\dagger V_\epsilon\le S/4$.

Set $F_\epsilon=V_\epsilon^\dagger$. In orthonormal eigenbases $(e_i)$ of
$\rho$ and $(v_j)$ of $A^\dagger A$ with eigenvalues $\lambda_i,\mu_j$
(including kernels),~\eqref{eq:sylvester} yields
$(F_\epsilon)_{ij}=\frac{R\lambda_i}{R\lambda_i+\mu_j+\epsilon}A_{ij}$.
Taking $\epsilon=1/k\to0$ gives a limit $F$ with $\|F\|_{\HS}\le\|A\|_{\HS}$,
$FF^\dagger\le R\rho/4$, and entries $F_{ij}=\frac{R\lambda_i}{R\lambda_i+\mu_j}A_{ij}$
(zero when $\lambda_i=\mu_j=0$).

\paragraph{Relation to earlier operator inequalities.}
For matrices (padding with zeros if necessary), the factor $1/4$ also
follows from the operator
arithmetic--geometric mean inequality~\cite{McI79,Kit92,BD93}.
Indeed, put $D_\epsilon=A^\dagger A+\epsilon I$ and solve
$SX+XD_\epsilon=AD_\epsilon^{-1/2}$. Then
$F_\epsilon=SXD_\epsilon^{1/2}$ by the adjoint of~\eqref{eq:sylvester},
and $2\|S^{1/2}XD_\epsilon^{1/2}\|\le\|SX+XD_\epsilon\|\le1$.
This gives $F_\epsilon F_\epsilon^\dagger\le S/4$.

There is also a connection with the harmonic mean in quantum hypothesis
testing. Put $C=AA^\dagger$ and $W_0=2FA^\dagger$. Multiplying the
adjoint of~\eqref{eq:sylvester} by $A^\dagger$ on the right and passing
to the limit gives $(SW_0+W_0C)/2=SC$. By the entry formula, $W_0$ maps
the support of $C$ into that of $S$ and vanishes on $\ker C$.
This is the equal-weight operator equation of Cheng and
Liu~\cite[Prop.~C.1(i)]{CL26}. Here we need the operator bound on $F$
itself.

\paragraph{Smoothing error.}
Returning to a component $\Lambda$ with
$\rho_\Lambda=\int g_B(y)A_y A_y^\dagger\,\dd\lambda_B(y)$, for almost every
$y$ we have $A_y^\dagger(\ker\rho_\Lambda)=0$. Writing
$u_j(y)=A_y v_j/\sqrt{\mu_j}$ on positive eigenvalues $\mu_j>0$ and using
$(t/(1+t))^2\le t^\theta$ ($t\ge0$, $0<\theta<1$) gives
\[
 \|A_y-F_y\|_{\HS}^2
 =\sum_{\lambda_i,\mu_j>0}\left(\frac{\mu_j}{R\lambda_i+\mu_j}\right)^2
 \mu_j|\langle e_i,u_j(y)\rangle|^2
 \le R^{-\theta}\sum_{\lambda_i,\mu_j>0}\lambda_i^{-\theta}\mu_j^{1+\theta}
 |\langle e_i,u_j(y)\rangle|^2.
\]
The sum on the right is the Petz--Rényi overlap of order $1+\theta$ between
$A_yA_y^\dagger$ and $\rho_\Lambda$~\cite{Petz86}, written in their
eigenbases using the Nussbaum--Szkoła distributions~\cite{NS09} (see
Ref.~\cite[Eq.~(2.22) of the preprint]{AJ24} for the general
infinite-dimensional form). Since the $n$-mode Gaussian state factors across
modes, integrating over $y$ yields
$\int g_B(y)\|A_y-F_y\|_{\HS}^2\,\dd\lambda_B(y)\le R^{-\theta}M_\theta^n$,
where $M_\theta$ is the single-mode moment computed next. Importantly, the
smoothed operator $F_y$ depends only on $R$, so the parameters
$(\theta,r_+,r_-)$ can be chosen independently for each $\Lambda$ without
worrying about measurability.

\subsection{Eigenbasis overlap and exact scalar integral}\label{app:cov}

For background on Gaussian states and their Rényi overlaps,
see Refs.~\cite{Weedbrook12,SLW18,AJ24}. Here we evaluate the average
over the heterodyne record by moving the calculation to the physical
modes using two Schmidt decompositions.

Fix $n=1$ and one component $\Lambda$ with physical moments $(A,B,z)$
in~\eqref{eq:abc} and thermal occupations $(m_1,m_2,m_c)$ in~\eqref{eq:occ}
(ratios $r_i=m_i/(1+m_i)$). Write $\vartheta_r=(1-r)\sum_{j\ge0}r^j\proj{j}$
and $\mathcal D(\alpha)$ for displacement by $\alpha$. By
Ref.~\cite[App.~A.1]{GM}, Alice's conditional state given $y$ is
$\mathcal D(d_0 y)\vartheta_{r_c}\mathcal D(d_0 y)^\dagger$ ($d_0=\bar z/B$),
while $\rho_{AB}$ is a two-mode squeeze of $\vartheta_{r_1}\otimes\vartheta_{r_2}$
with parameter $w=2\bar z/(A+B-1+e)$ ($\omega=|w|^2<1$), since squeezing
input occupations $(M_1,M_2)$ by $w$ gives heterodyne moments
\begin{equation}\label{eq:squeezed}
 A'=\frac{1+M_1+\omega M_2}{1-\omega},\quad
 B'=\frac{1+M_2+\omega M_1}{1-\omega},\quad
 \bar z'=\frac{w(1+M_1+M_2)}{1-\omega},
\end{equation}
which match $(A,B,\bar z)$ at $M_i=m_i$.

To compute the single-mode moment
$M_\theta=\int g_B(y)\sum_{\lambda_i,\mu_j>0}\lambda_i^{-\theta}\mu_j^{1+\theta}
|\langle e_i,u_j(y)\rangle|^2\,\dd^2y/\pi$, compare two Schmidt
decompositions of $\ket{\Lambda}$: between $AB$ and $E_0$,
$\ket{\Lambda}=\sum_i\sqrt{\lambda_i}\ket{v_i}\ket{e_i}$; after projecting
Bob onto $\bra{\bar y}$, between $A$ and $E_0$,
\[
 \sum_i\sqrt{\lambda_i}\bigl((I\otimes\bra{\bar y})v_i\bigr)\otimes e_i
 =\sqrt{g_B(y)}\sum_j\sqrt{\mu_j}\,\mathcal D(d_0 y)\ket{j}\otimes u_j(y).
\]
Projecting onto $\mathcal D(d_0 y)\ket{j}\otimes e_i$ and squaring gives
\[
 \lambda_i|\langle j|\mathcal D(d_0 y)^\dagger(I\otimes\bra{\bar y})v_i\rangle|^2
 =g_B(y)\mu_j|\langle e_i,u_j(y)\rangle|^2.
\]
Set $r=r_c^\theta$ (or $r=1$ when $r_c=0$), so that
$\mu_j^\theta=(1-r_c)^\theta r^j$. Multiplying by
$\lambda_i^{-\theta}\mu_j^\theta$ and summing yields
\begin{equation}\label{eq:heated}
 M_\theta=(1-r_c)^\theta\int\Tr\!\left[\rho_{AB}^{1-\theta}
 \bigl(\mathcal D(d_0 y)r^N\mathcal D(d_0 y)^\dagger\otimes\proj{\bar y}\bigr)\right]
 \frac{\dd^2y}{\pi}.
\end{equation}
(When $r_c=0$, the conditional state on $A$ is pure, so all $j>0$ terms
vanish in the Schmidt overlap above and $r^N=I$ gives the exact same trace.)
Normalising $\rho_{AB}^{1-\theta}$ preserves the squeeze $w$, multiplies
its trace by $H(r_1,1-\theta)H(r_2,1-\theta)$, and replaces $r_i$ by
$\tilde r_i=r_i^{1-\theta}$, while $d_0$ remains fixed to the original
state. Substituting the coherent-state representation
$\mathcal D(d_0 y)r^N\mathcal D(d_0 y)^\dagger
=r^{-1}\int e^{-(r^{-1}-1)|\alpha-d_0 y|^2}\proj{\alpha}\,\dd^2\alpha/\pi$
into~\eqref{eq:heated}, the complex Gaussian variable $\alpha-d_0 y$ under
the normalised state proportional to $\rho_{AB}^{1-\theta}$ has variance
$V_\theta=A'+|d_0|^2 B'-2\Rea(d_0 z')$. Evaluating~\eqref{eq:squeezed} at
$M_i=\tilde r_i/(1-\tilde r_i)$ gives
\begin{equation}\label{eq:warm}
 V_\theta=1+\frac{1}{1-\omega}\left(\frac{\tilde r_1}{1-\tilde r_1}
 |1-\bar w d_0|^2+\frac{|d_0-w|^2}{1-\tilde r_2}\right),
\end{equation}
and using $\E e^{-s|Z|^2}=(1+sV)^{-1}$ at $s=r^{-1}-1$ yields the exact
formula
\begin{equation}\label{eq:exactmoment}
 M_\theta=\frac{(1-r_c)^\theta H(r_1,1-\theta)H(r_2,1-\theta)}
 {r+(1-r)V_\theta}.
\end{equation}

\subsection{Interval upper bound}

Abbreviate $x_1=r_1$, $x_2=r_2$, and $\Delta_0=1-x_1+x_1(1-x_2)\omega$.
From~\eqref{eq:squeezed},
$r_c=x_1(1-\omega)/(1-x_1 x_2\omega)$,
$d_0=w(1-x_1 x_2)/\Delta_0$, and $1-r_c=\Delta_0/(1-x_1 x_2\omega)$, so
\eqref{eq:warm} becomes
\[
 V_\theta=1+\frac{1-\omega}{\Delta_0^2}\left(
 \frac{x_1^{1-\theta}(1-x_1)^2}{1-x_1^{1-\theta}}
 +x_1^2\omega\,\frac{(1-x_2)^2}{1-x_2^{1-\theta}}\right).
\]
For $0<y<1$, the derivative of $(1-y^s)^{-1}$ in $y$ equals
$s/[4y\sinh^2(s|\ln y|/2)]$, which decreases with $s>0$ (since
$(\sinh z)/z$ increases). Hence $c(y,\theta)^{-1}=(1-y^\theta)^{-1}-(1-y)^{-1}$
and $d(y,\theta)$ in~\eqref{eq:cd} both increase with $y$. For
$0\le y\le r_+$ and $c_+=c(r_+,\theta)$, this gives
$c_+(y^\theta-y)\le(1-y)(1-y^\theta)$, or equivalently
$(1-y)^2/(1-y^{1-\theta})\ge(1-y)+yc_+$ and
$y^{1-\theta}(1-y)^2/(1-y^{1-\theta})\ge y(1-y)+yc_+$. Substituting these
bounds at $y=x_1,x_2$ gives
\[
 V_\theta\ge\frac{1}{1-r_c}+\frac{c_+ r_c}{(1-r_c)^2},\qquad
 r+(1-r)V_\theta\ge\frac{1-r_c^{1+\theta}}{1-r_c}\bigl(1+c_+\,d(r_c,\theta)\bigr).
\]
Since $r_-\le r_c$ and $d(\cdot,\theta)$ is increasing,
\eqref{eq:exactmoment} yields $M_\theta\le\mathcal H_\theta(\Lambda;r_+,r_-)$
(including $r_c=0$, where the denominator is $1$), establishing
\eqref{eq:filter-props} from~\eqref{eq:filter-test}.

\subsection{Measurability and continuous records}\label{sec:continuous}

The coherent maps $\Lambda\mapsto\phi_\Lambda$ and $y\mapsto\ket{\bar y}$
are norm-continuous, so $A_{\Lambda,y}$ and $\rho_\Lambda$ are measurable.
Since $g_B(y)\le 1$ ($B\ge1$), $\|F_{\Lambda,U_jy}\|_{\HS}\le 1$,
$\|M_\Lambda\|\le 1$, and $\int_\G(T\beta)^2\,\dd\nu\le\Cq$,
\eqref{eq:branch} is a well-defined integral. Cauchy--Schwarz in
$\Lambda$ and interchanging the integrals with $\sum_{\word}\proj{l_{\word}}\le\FA I$
and $\int g_B\,\dd\lambda_B=1$ ensure that all terms in
\eqref{eq:branch}--\eqref{eq:candidate} are integrable in trace norm, and
each map $\Phi_j$ commutes with the integral.

\end{document}